\documentclass[11pt]{article}
\usepackage{mathrsfs}
\usepackage{latexsym,amsmath,amssymb,amsfonts,indentfirst,mathtools}
\usepackage[noadjust]{cite}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={On the location-domination conjecture},
  pdfauthor={Qing Cui, Yiyang Lu, Changqing Xi}
}
\allowdisplaybreaks

\newtheorem{theo}{Theorem}[section]
\newtheorem{ques}[theo]{Question}
\newtheorem{lem}[theo]{Lemma}
\newtheorem{prop}[theo]{Proposition}
\newtheorem{conj}[theo]{Conjecture}
\newtheorem{prob}[theo]{Problem}

\def\qed{\hfill \rule{4pt}{7pt}}
\def\pf{\noindent {\it Proof.} }

\tikzset{
 vertex/.style={circle,draw,fill=black,inner sep=0pt,minimum size=5.6pt},
 emptyvertex/.style={circle,draw,fill=white,line width=.8pt,inner sep=0pt,minimum size=6pt},
 column/.style={rectangle,draw,fill=white,line width=.7pt,inner sep=0pt,minimum size=5.5pt},
 graph/.style={line width=.6pt,line cap=round,line join=round,font=\small}
}

\begin{document}

\title{On the location-domination conjecture}
\author{%
  Qing Cui$^1$\thanks{E-mail: cui@nuaa.edu.cn.}\hspace{.37em},\,
  Yiyang Lu$^1$\thanks{E-mail: yiyanglu@nuaa.edu.cn.}\hspace{.37em} and\,
  Changqing Xi$^2$\thanks{E-mail: xcqmath@163.com (Corresponding author).}\hspace{.37em}\\
  \\
  $^1$School of Mathematics\\
  Nanjing University of Aeronautics and Astronautics\\
  Nanjing 210016, P.R. China\\
  \\
  $^2$School of Mathematical Sciences\\
  Tianjin University of Technology\\
  Tianjin 300384, P.R. China}
\date{}

\begingroup
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or\dagger\or\ddagger\or\ast\fi}}
\makeatother
\maketitle
\endgroup

\begin{abstract}
A set $D\subseteq V(G)$ is a locating-dominating set of a graph $G$ if the sets
$N_G(v)\cap D$, for $v\in V(G)\setminus D$, are nonempty and pairwise distinct.
The location-domination number of $G$, denoted by $\gamma_L(G)$, is the minimum
cardinality of a locating-dominating set of $G$.
A graph is twin-free if, for every pair of distinct vertices, there is a third
vertex adjacent to exactly one of them.
Strengthening an earlier conjecture of Garijo, Gonz\'alez and M\'arquez,
Foucaud and Henning conjectured that $\gamma_L(G)\leq n/2$ for every twin-free
graph $G$ of order $n$ without isolated vertices.
In this paper, we prove both conjectures by showing that every such graph admits
a minimum locating-dominating set whose complement is also a locating-dominating set.
Foucaud and Henning further asked whether $\gamma_L(G)\leq\alpha'(G)$ holds
for every connected twin-free cubic graph $G$, where $\alpha'(G)$ denotes
the matching number of $G$.
We answer their question affirmatively by proving this bound for all twin-free
graphs without isolated vertices.
Using the Tutte-Berge formula, we also show that this more general statement
is in fact equivalent to the conjecture of Foucaud and Henning.
\end{abstract}

\hspace{10pt}{\bf Keywords:} location-domination, twin-free graph, LD-partition, matching number

\hspace{10pt}{\bf Mathematics Subject Classification:} 05C69, 05C70

\newpage

\section{Introduction}

All graphs are finite, simple and undirected. For a graph $G$, let $V(G)$, $E(G)$ and $|G|$
denote its vertex set, edge set and order, respectively. For $U\subseteq V(G)$, write $G[U]$
for the subgraph induced by $U$ and $G-U$ for $G[V(G)\setminus U]$.
The open and closed neighborhoods of $v$ are $N_G(v)=\{u:uv\in E(G)\}$ and
$N_G[v]=N_G(v)\cup\{v\}$. We omit the subscript $G$ when the graph is clear.
Distinct vertices $u,v$ are \emph{twins} if $N(u)=N(v)$ (open twins) or $N[u]=N[v]$ (closed twins).
A third vertex \emph{distinguishes} $u,v$ if it is adjacent to exactly one of them.
Thus $G$ is \emph{twin-free} if and only if every pair of distinct vertices is distinguished by a third vertex.

The \emph{code} of $v$ on $D\subseteq V(G)$ is $N(v)\cap D$.
We call $D$ a \emph{dominating set} if the codes of vertices outside $D$ are nonempty,
a \emph{locating set} if they are pairwise distinct, and a \emph{locating-dominating set}
(\emph{LD-set}) if both conditions hold.
The minimum sizes of a dominating set and an LD-set are the \emph{domination number} $\gamma(G)$
and the \emph{location-domination number} $\gamma_L(G)$, respectively.
Every superset of an LD-set is an LD-set, since restriction recovers the original codes.
Location-domination was introduced by Rall and Slater~\cite{RS84} and Slater~\cite{Sl87,Sl88}.
For a survey, see Lobstein, Hudry and Charon~\cite{LHC20}.

In 1962, Ore~\cite{Or62} proved that $\gamma(G)\leq n/2$ for every graph $G$ of order $n$ without isolated vertices.
For $\gamma_L(G)$ this fails even for stars. In a star of order $n\geq 3$ the leaves are open twins,
so every LD-set contains at least $n-2$ leaves. For $n\geq5$ this exceeds $n/2$.
It is therefore natural to consider twin-free graphs.

Garijo, Gonz\'alez and M\'arquez~\cite{GGM14} conjectured that for all sufficiently large $n$,
the maximum location-domination number of a connected twin-free graph of order $n$ is $\lfloor n/2\rfloor$.
Foucaud and Henning~\cite{FH16} proposed the following stronger form of the location-domination conjecture.

\begin{conj}{\rm(\cite{FH16,GGM14})}\label{conj1.1}
Let $G$ be a twin-free graph of order $n$ without isolated vertices. Then $\gamma_L(G)\leq n/2$.
\end{conj}

Conjecture~\ref{conj1.1} is sharp even for trees. For $k\geq 2$, attach a leaf to each vertex of
a path of order $k$ to obtain $T$~\cite{FHLS16}, and subdivide one pendant edge of $T$ once to obtain $T'$.
Both trees are twin-free. Their $k$ leaves have distinct neighbors, open twins of degree at least two
would give a $4$-cycle, and closed twins would lie in a triangle or form a component of order two.
Every dominating set meets each of the $k$ disjoint pendant edges.
The neighbors of the leaves form an LD-set in each tree. The leaves have distinct singleton
codes on this set, and in $T'$ the only nonleaf outside it has at least two neighbors in it.
Thus $\gamma_L(T)=\gamma_L(T')=k$.
The exclusion of isolated vertices is necessary. Adding one to a path of order four gives
a twin-free graph of order five with location-domination number three.

For graphs as in Conjecture~\ref{conj1.1}, Garijo et al.~\cite{GGM14} obtained the bound $2n/3+1$,
which Foucaud, Henning, L\"owenstein and Sasse~\cite{FHLS16} improved to $2n/3$.
By maximizing the sum of the numbers of distinct codes on the two sides of a partition,
Bousquet et al.~\cite{BCFJM25} further improved the bound to $\lceil 5n/8\rceil$.
Recently, Santra~\cite{Sa26} obtained the bound $3n/5+1$.

Garijo et al.~\cite{GGM14} verified the conjecture for graphs without $4$-cycles and for graphs
with an independent set of size at least $n/2$. It also holds for split and co-bipartite
graphs~\cite{FHLS16}, line graphs~\cite{FH17}, maximal outerplanar graphs~\cite{CGHHMMT21}
and block graphs~\cite{CFPW24}.
Henning and L\"owenstein~\cite{HL12} proved the conjecture for cubic graphs without an induced
$K_{1,3}$, and Balbuena, Foucaud and Hansberg~\cite{BFH15} for cubic graphs without $3$- or $4$-cycles.
Foucaud and Henning~\cite{FH16} settled the cubic case. Chakraborty, Hakanen and Lehtil\"a~\cite{CHL26}
extended it to subcubic graphs, answering a question in~\cite{Fo22,FH16}.

A partition $(X,Y)$ of $V(G)$, allowing empty parts, is an \emph{LD-partition} if both parts
are LD-sets of $G$~\cite{FMPP26,Ze98}.
Chakraborty, Foucaud, Henning and Laihonen~\cite{CFHL26} proved that every graph without
isolated vertices admits a partition into a dominating set and an LD-set.
For twin-free graphs without isolated vertices, both parts can be LD-sets if the graph is
bipartite~\cite{GGM14} or a block graph~\cite{CFPW24}.
Foucaud, Maniya, Paul and Pradhan~\cite{FMPP26} proved the same for maximal outerplanar,
split, co-bipartite and distance-hereditary graphs.

Since the smaller part of an LD-partition has size at most $|G|/2$, an affirmative answer
to the following question would imply Conjecture~\ref{conj1.1}.

\begin{ques}{\rm(\cite{CFHL26,FH16,FHLS16,FMPP26,GGM14})}\label{ques1.2}
Does every twin-free graph without isolated vertices admit an LD-partition?
\end{ques}

We answer Question~\ref{ques1.2} affirmatively and show that one part can be a minimum LD-set.

\begin{theo}\label{theo1.3}
Let $G$ be a twin-free graph without isolated vertices.
Then $G$ has a minimum LD-set $D$ such that $V(G)\setminus D$ is also an LD-set of $G$.
\end{theo}

Bousquet et al.~\cite[Question~1.4]{BCFJM25} asked whether the vertex set of every twin-free graph
can be partitioned into two locating sets. Theorem~\ref{theo1.3} also gives an affirmative
answer to this question. Indeed, if $G$ has an isolated vertex $v$, then $v$ is unique.
Applying Theorem~\ref{theo1.3} to $G-v$ and adding $v$ to either part gives the desired
partition, since $v$ is the only vertex with an empty code on the opposite part.

Garijo et al.~\cite{GGM14} observed that the complement of an inclusion-minimal LD-set need not be an LD-set.
This holds even for a minimum LD-set. Add vertices $d,e,f$ and edges $bd,ae,ef$ to a triangle $abc$.
The only pairs of vertices of equal degree $\{a,b\},\{c,e\},\{d,f\}$ are distinguished by $d,b,b$, respectively,
so the graph is twin-free. On $D=\{b,d,e\}$ the codes of $a,c,f$ are $\{b,e\},\{b\},\{e\}$, respectively.
Thus $D$ is an LD-set, and it is minimum since two vertices give at most three distinct nonempty
codes to the other four. Its complement fails to dominate $d$.

A \emph{matching} is a set of pairwise vertex-disjoint edges. It covers their ends and misses all other vertices,
and is \emph{perfect} if it covers every vertex. The \emph{matching number}
of $G$, denoted by $\alpha'(G)$, is the size of a maximum matching of $G$.
Lim~\cite{Li26} proved that for any perfect matching $M$ of a $2$-degenerate graph $G$,
there is an LD-partition of $G$ separating the ends of every edge of $M$.

Since $\alpha'(G)\leq |G|/2$, it is natural to ask whether $\gamma_L(G)\leq\alpha'(G)$
under the assumptions of Conjecture~\ref{conj1.1}.
Garijo et al.~\cite{GGM14} proved this for connected twin-free graphs of order at least four without $4$-cycles.
In proving Conjecture~\ref{conj1.1} for cubic graphs, Foucaud and Henning~\cite{FH16} used maximum
matchings and were led to the following problem, also discussed by Foucaud~\cite{Fo22}.

\begin{prob}{\rm(\cite{FH16})}\label{prob1.4}
Does $\gamma_L(G)\leq\alpha'(G)$ hold for every connected twin-free cubic graph $G$?
More generally, for which classes of twin-free graphs does this inequality hold?
\end{prob}

Our second result answers Problem~\ref{prob1.4} without requiring $G$ to be cubic or connected.

\begin{theo}\label{theo1.5}
Let $G$ be a twin-free graph of order $n$ without isolated vertices. Then
\begin{align*}
\gamma_L(G)\leq\alpha'(G)\leq\frac{n}{2}.
\end{align*}
In particular, if $\gamma_L(G)=n/2$, then $G$ has a perfect matching.
\end{theo}

Both Theorems~\ref{theo1.3} and~\ref{theo1.5} imply Conjecture~\ref{conj1.1}.
In Proposition~\ref{prop7.3}, we show that Theorem~\ref{theo1.5}
is in fact equivalent to Conjecture~\ref{conj1.1}.

The matching bound is sharp even when $\alpha'(G)/|G|$ is arbitrarily small.
Consider the bipartite graph $G$ from~\cite{FH16} with one part $A$ of size $k\geq 2$
and the other consisting of one vertex $v_B$ with $N(v_B)=B$ for each nonempty $B\subseteq A$.
These neighborhoods are distinct and nonempty, so $A$ is an LD-set.
The vertices of $A$ have distinct pendant neighbors. Vertices in opposite parts cannot be open twins,
and closed twins in a bipartite graph would form an isolated edge. Thus $G$ is twin-free.
The $k$ pendant edges $av_{\{a\}}$, $a\in A$, form a maximum matching since every edge meets $A$.
Every dominating set meets all $k$ disjoint edges, so $\gamma_L(G)=\alpha'(G)=k$ and $|G|=k+2^k-1$.

The rest of this paper is organized as follows.
Section 2 introduces vertex exchanges on an LD-partition of an induced subgraph.
In Sections 3 and 4, we use paths associated with the adjacency matrix between the parts
to show that the exposed vertices induce a clique or an independent set.
In Section 5, we use a parity argument to select equally many rows and columns of this matrix
so that the remaining rows distinguish all unselected columns.
In Section 6, we combine this selection lemma with the result of Section 4 to complete
the proof of Theorem~\ref{theo1.3}.
In Section 7, we prove Theorem~\ref{theo1.5}
and Proposition~\ref{prop7.3}.

\section{Admissible pairs and exchanges}

In this section, we choose an LD-partition $(X,Y)$ of an induced subgraph of $G$
by maximizing first $|Y|$ and then $|X|$.
We then introduce vertex exchanges that preserve the adjacencies between the two parts.

Let $G$ be a twin-free graph of order $n$ without isolated vertices.
For disjoint $X,Y\subseteq V(G)$, we call $(X,Y)$ \emph{admissible} if it is an LD-partition of $G[X\cup Y]$.
Let $\eta(u,v)=1$ if $uv\in E(G)$ and $\eta(u,v)=0$ otherwise.
Adjoin two distinct \emph{formal indices} $0_X,0_Y$ outside $V(G)$ and put $\eta(u,v)=0$ if either index is formal.
We use $\eta$ to extend codes and distinctions to these indices. In particular, each formal index
has the empty code on every vertex set.
Let
\begin{align*}
X^+=X\cup\{0_X\},\qquad Y^+=Y\cup\{0_Y\},\qquad
M=(\eta(a,c))_{a\in X^+,\,c\in Y^+}.
\end{align*}
We call the indices in $X\cup Y$ \emph{real}.
Write $M_{ac}$ for the entry in row $a$ and column $c$ and $M[I,J]$ for the submatrix
on rows $I\subseteq X^+$ and columns $J\subseteq Y^+$.

The \emph{support} of a row or column is the set of indices at which its entry is $1$.
A row distinguishes two columns if its entries in them differ, and similarly for a column.
The row and column supports in $M[X,Y]$ are the codes of each part on the other.
Since the formal row and column have empty supports, $(X,Y)$ is admissible if and only if
the rows of $M$ are pairwise distinct and so are its columns.

\begin{lem}\label{lem2.1}
For every LD-set $D$ of $G$, there exists a subset $X'$ of $D$ such that
$(X',V(G)\setminus D)$ is admissible. Consequently,
\begin{align}\label{eqn2}
\max\{|Y|:(X,Y)\text{ is admissible}\}=n-\gamma_L(G).
\end{align}
\end{lem}

\pf Let $Y=V(G)\setminus D$.
In the adjacency matrix between $D$ and $Y$, the columns are nonzero and pairwise distinct.
Keep one copy of each distinct nonzero row and let $X'$ be the corresponding subset of $D$.
Each column still contains a $1$, and any two columns still differ in a retained row.
Thus $(X',Y)$ is admissible.

Taking a minimum LD-set $D$ gives the lower bound in~\eqref{eqn2}.
Conversely, for any admissible $(X,Y)$, the set $X$ dominates and distinguishes the vertices of $Y$.
Hence $V(G)\setminus Y$ is an LD-set of $G$ and $|Y|\leq n-\gamma_L(G)$. \qed

\bigskip

Choose an admissible pair $(X,Y)$ maximizing $|Y|$ and, subject to this, $|X|$.
We call such a pair \emph{optimal} and the vertices of $S=V(G)\setminus(X\cup Y)$ \emph{uncovered}.
By Lemma~\ref{lem2.1}, $\gamma_L(G)=|X|+|S|$.
If $S=\emptyset$, then $X$ is a minimum LD-set with complement $Y$ also an LD-set,
as desired. This includes $n=0$, when both parts may be empty.

Suppose $S\neq\emptyset$. Fix $s\in S$ and put $G_0=G[X\cup Y\cup\{s\}]$.
Then
\begin{align}\label{eqn3}
\gamma_L(G_0)=|X|+1.
\end{align}
Indeed, $X\cup\{s\}$ is an LD-set of $G_0$, and any smaller LD-set of $G_0$
together with $S\setminus\{s\}$ would give an LD-set of $G$ of size less than $|X|+|S|$.
We shall contradict~\eqref{eqn3} by constructing an LD-set of $G_0$ of size $|X|$.

Regard $X$ and $Y$ as sets of row and column positions, respectively, and $s$ as the uncovered position.
Two positions are \emph{opposite} if one is a row and the other a column.
A \emph{state} is a permutation $\pi$ of $V(G_0)$ satisfying
\begin{align*}
\eta(\pi(a),\pi(c))=M_{ac}\qquad(a\in X,\ c\in Y).
\end{align*}
Initially $\pi$ is the identity.
The vertex $\pi(p)$ occupies position $p$, and $u=\pi(s)$ is the \emph{exposed vertex}.
We extend $\pi$ to fix both formal indices and write $\pi(I)=\{\pi(p):p\in I\}$ for a set $I$ of positions.
Since $M$ is unchanged, $(\pi(X),\pi(Y))$ is optimal with uncovered vertices $u$ and those of $S\setminus\{s\}$.

\begin{lem}\label{lem2.2}
In any state $\pi$, for each uncovered vertex $w$ there exist unique indices
$i(w)\in X^+$ and $j(w)\in Y^+$ such that
\begin{align*}
\eta(w,\pi(c))=M_{i(w)c}\quad(c\in Y),\qquad
\eta(\pi(a),w)=M_{a j(w)}\quad(a\in X).
\end{align*}
Moreover, for any two distinct uncovered vertices $w$ and $z$, we have
\begin{align}\label{eqn4}
\eta(w,z)=\eta(\pi(i(w)),z)=M_{i(w)j(z)}=\eta(w,\pi(j(z))).
\end{align}
At least one of $i(w)$ and $j(w)$ is real.
\end{lem}

\pf Consider the columns $c\in Y$ for which $w$ is adjacent to $\pi(c)$.
If this set differs from every row support, including the empty support of the zero row,
then adjoining $w$ as a row preserves all column distinctions and increases $|X|$,
a contradiction. This gives $i(w)$, and the maximality of $|Y|$ similarly gives $j(w)$.
Both are unique by admissibility.

Now adjoin $w$ as a row and $z$ as a column.
Only the new row and row $i(w)$, or the new column and column $j(z)$, can coincide.
By definition, $\eta(\pi(i(w)),z)=M_{i(w)j(z)}=\eta(w,\pi(j(z)))$.
If $\eta(w,z)\neq M_{i(w)j(z)}$, the new column distinguishes the two rows and the new row
distinguishes the two columns, even when one or both indices are formal.
This gives an admissible pair with both parts larger, contrary to optimality. This proves~\eqref{eqn4}.
If both indices of $w$ were formal, $w$ would have no neighbor in $\pi(X)\cup\pi(Y)$
and, by~\eqref{eqn4}, no uncovered neighbor, a contradiction. \qed

\bigskip

The indices $i(w)$ and $j(w)$ depend on the state, which we omit from the notation.
A \emph{row exchange} interchanges $u=\pi(s)$ and $\pi(i(u))$ if $i(u)$ is real.
A \emph{column exchange} uses $j(u)$ in the same way.
At least one exchange is possible by Lemma~\ref{lem2.2}.
Each preserves $M$ and is reversible since the two vertices have the same code on the opposite side.

We shall use two observations.
\begin{itemize}
\item [(i)] By~\eqref{eqn4}, each vertex of $S\setminus\{s\}$ is adjacent to both or neither
of the vertices in each exchange, hence to all or none of the vertices that can be exposed from the identity.
\item [(ii)] Let $e=M_{i(u)j(u)}$.
By the definition of $j(u)$, $\eta(u,\pi(i(u)))=e$ if $i(u)$ is real.
Similarly, $\eta(u,\pi(j(u)))=e$ if $j(u)$ is real.
The inverse exchange involves the same pair, so $e$ is constant on all states reachable
from the identity. If either index of an exposed vertex is ever formal, then $e=0$.
\end{itemize}

From the identity at time $0$, alternate row and column exchanges in both directions,
starting with a row exchange forwards and a column exchange backwards.
Stop in either direction when the required index is formal.
We call the resulting sequence of exchanges the \emph{alternating sequence}.
Write $\pi_t$ for the state at time $t$, $v_t=\pi_t(s)$ and $p_t$ for the position interchanged with $s$
between times $t$ and $t+1$, whenever defined.
By reversibility, $p_t$ is a row for even $t$ and a column for odd $t$, including negative $t$, and
\begin{align*}
\pi_t(p_t)=v_{t+1},\qquad \pi_{t+1}(p_t)=v_t.
\end{align*}
Let $P$ be the set of positions $p_t$ and $O$ the set of vertices $v_t$.
Call the positions in $P$ \emph{local} and put $R=X\cap P$ and $C=Y\cap P$.

\begin{lem}\label{lem2.3}
Every state obtainable from the identity by exchanges occurs in the alternating sequence, and
\begin{align}\label{eqn5}
O=\{s\}\cup P=\{s\}\cup R\cup C,
\end{align}
where each position on the right is identified with its original occupant.
If the sequence is infinite in either direction, then it is periodic in both directions.
\end{lem}

\pf Two consecutive exchanges of the same type undo each other, since the corresponding index is unique.
After cancelling all such pairs, the remaining exchanges alternate.
Their first type determines whether they follow the sequence forwards or backwards.
In either direction, each $x\in X\cup Y$ stays at $x$ until this position is first used,
when $x$ is exposed. Conversely, only $s$ and positions in $P$ are ever interchanged.
This proves~\eqref{eqn5} and shows that $\pi_t(\{s\}\cup P)=O$ at every time $t$.

Record the state and the type of the next exchange.
Each such pair has at most one successor and one predecessor, since the preceding exchange
is reversible and of the other type.
There are finitely many pairs, so an infinite sequence repeats a pair and hence contains a cycle.
Every pair on the cycle already has its unique predecessor and successor there.
Thus the sequence is periodic in both directions, using every position of $P$
infinitely often in each direction. \qed

\bigskip

The sequence is \emph{uniform} if $\eta(u,v)=e$ for all distinct $u,v\in O$ and \emph{nonuniform} otherwise.
Since at least one exchange is possible, uniformity is equivalent to $O$ inducing a clique or an independent set.

\begin{lem}\label{lem2.4}
If the alternating sequence is nonuniform, then it is periodic and there exists an odd integer $h\geq 3$
such that any $h+1$ consecutive vertices of the sequence $(v_t)$ are pairwise distinct and,
for every integer $t$,
\begin{align}\label{eqn6}
\eta(v_t,v_{t+j})=
\begin{cases}
e & \text{if }1\leq j<h,\\
1-e & \text{if }j=h.
\end{cases}
\end{align}
\end{lem}

\pf Choose distinct vertices $v_t,v_{t+h}$ with $\eta(v_t,v_{t+h})=1-e$ and $h>0$ minimum.
Since $\eta(v_t,v_{t+1})=e$, we have $h>1$.
Neither endpoint occurs at an intermediate time, as this would give a shorter pair.
A vertex cannot change positions without being exposed.
Thus $v_{t+h}$ occupies $p_{t+h-1}$ from time $t$ through time $t+h-1$,
and $v_t$ occupies $p_t$ from time $t+1$ through time $t+h$.

If $h$ were even, $p_t$ and $p_{t+h-1}$ would be on opposite sides.
The exchange at $p_t$ would give $\eta(v_{t+1},v_{t+h})=\eta(v_t,v_{t+h})=1-e$,
contrary to minimality. Hence $h$ is odd and $h\geq 3$.

At time $t+h$ the required exchange is on the side opposite to $p_t$.
If the required index were formal, then $e=0$ and $v_{t+h}$ would have no neighbor
on the side containing $v_t$, contradicting $\eta(v_t,v_{t+h})=1$.
Thus $p_{t+h}$ is defined, and the exchange leaves $v_t$ in place, giving
$\eta(v_t,v_{t+h+1})=1-e$.
Since $v_t$ stays at $p_t$ and $v_{t+h}$ moves to $p_{t+h}$, the newly exposed vertex differs from both.
If it were $v_{t+j}$ for some $1\leq j<h$, then $\eta(v_t,v_{t+j})=1-e$, contrary to minimality.
It has therefore occupied $p_{t+h}$ since time $t$.
As $p_{t+h}$ and $p_t$ are on opposite sides, the exchange at $p_t$ gives
\begin{align*}
\eta(v_{t+1},v_{t+h+1})=\eta(v_t,v_{t+h+1})=1-e.
\end{align*}

Repeating this argument gives an infinite forward sequence, periodic in both directions by Lemma~\ref{lem2.3}.
Hence $v_t\neq v_{t+h}$ and $\eta(v_t,v_{t+h})=1-e$ for every $t$.
If $v_t=v_{t+j}$ for some $1\leq j<h$, the pair $v_{t+j},v_{t+h}$ would contradict minimality.
This proves pairwise distinctness, and the remaining equalities in~\eqref{eqn6} follow from the choice of $h$. \qed

\section{Essential rows and columns}

In this section, we construct an auxiliary graph on the essential rows and columns of $M$
and show that each component is a path.
If the alternating sequence is nonuniform, we show that the exchanges visit the paths
containing local positions in a fixed cyclic order.

The \emph{symmetric difference} of two sets $A,B$ is $A\mathbin{\triangle}B=(A\setminus B)\cup(B\setminus A)$.
A family of sets is \emph{nested} if any two members are comparable by inclusion.
A column $c$ is \emph{essential} if deleting it makes two rows of $M$ equal.
Two rows that become equal upon deleting $c$ form a \emph{pair of witnesses} for $c$.
Their supports have symmetric difference $\{c\}$.
Define essential rows and their witnesses analogously.
A formal index may be a witness but cannot be essential.

\begin{lem}\label{lem3.1}
Let $u$ be exposed in a state $\pi$ and put $z=\pi(j(u))$, possibly $0_Y$.
If the occupant $w$ of a real column $c\neq j(u)$ satisfies $\eta(w,u)\neq\eta(w,z)$,
then $c$ is essential. The analogous assertion holds for rows.
\end{lem}

\pf Suppose $c$ is not essential. Move $w$ to the row side and put $u$ in the vacated column.
Deleting $c$ leaves the old rows distinct, including the zero row.
On these rows the new column agrees only with column $j(u)$.
The new row has unequal entries $\eta(w,u)$ and $\eta(w,z)$ in these columns, even if $z=0_Y$.
Thus it distinguishes the two columns and differs from all old rows, whose entries there are equal.
This gives an admissible pair with one more row and as many columns, contrary to optimality.
Interchanging rows and columns similarly gives one more column. \qed

\bigskip

Consequently, each nonessential real position outside $P$ has a fixed occupant adjacent to all or none of $O$.
Indeed, if the occupant of $c\in Y\setminus C$ has both a neighbor and a nonneighbor in $O$,
it distinguishes two consecutive exposed vertices. This must be a column exchange,
since a row exchange preserves adjacency to that occupant. Thus $c$ is essential by Lemma~\ref{lem3.1}.
The row case is symmetric.

\begin{lem}\label{lem3.2}
If the alternating sequence is nonuniform, then every local position is essential.
\end{lem}

\pf Fix $p_t$ and let $h$ be as in Lemma~\ref{lem2.4}.
After the exchange at $p_t$, $v_t$ stays there through time $t+h$, since it is not exposed again
in this period. Thus $p_{t+h-1}\neq p_t$, and these positions are on the same side since $h$ is odd.
By~\eqref{eqn6}, $v_t$ distinguishes the vertices $v_{t+h-1},v_{t+h}$ exchanged at $p_{t+h-1}$.
Hence $p_t$ is essential by Lemma~\ref{lem3.1}. \qed

\bigskip

For each essential row or column, independently choose a pair of witnesses.
Form a bipartite graph $\Gamma$ on the essential rows and columns by joining two positions
if either is a chosen witness for the other.

\begin{lem}\label{lem3.3}
An essential row $r$ is a chosen witness for an essential column $c$
if and only if $c$ is a chosen witness for $r$.
Every component of $\Gamma$ is a path, possibly a single vertex.
\end{lem}

\pf Consider the $2\times 2$ submatrix on the two rows chosen for $c$ and the two columns chosen for $r$.
Its columns differ only at $r$ in the full matrix, so the number of $1$'s in the submatrix is odd
exactly when $r$ is one of the two chosen rows.
Counting by rows instead, this number is odd exactly when $c$ is one of the two chosen columns.

Each vertex of $\Gamma$ is therefore adjacent only to its chosen witnesses and has degree at most two.
On a cycle, the neighbors of each column would be its two row witnesses.
Passing from row to row changes only the entry in the intervening column.
Each such entry changes once around the cycle, so we cannot return to the initial row. \qed

\bigskip

By a \emph{path of $\Gamma$} we mean a component.
As in the proof of Lemma~\ref{lem3.3}, two rows on a path differ precisely in the intervening columns.
In particular, all rows on the path agree in every column outside it, and similarly for columns.
At an endpoint, a chosen witness outside $\Gamma$ is called a \emph{missing witness}.
It is either formal or a nonessential real index. An isolated vertex has two missing witnesses.

For the rest of this section and throughout Section 4, suppose that the alternating sequence is nonuniform.
Let $h$ be as in Lemma~\ref{lem2.4}.
Let $W$ be $M$ if $e=0$ and its entrywise complement if $e=1$. The witnesses are unchanged.
For a row $r$ and a column $c$, write $W(r,c)=W(c,r)$ for their entry in $W$.
For a real row $r$ and a real column $c$, at every time $t$ in the sequence we have
$W(r,c)=1$ exactly when $\eta(\pi_t(r),\pi_t(c))\neq e$.

Recall that $R$ and $C$ are the sets of local rows and columns, respectively.
For each local position $x$, let $\Sigma(x)$ be its support in $W[R,C]$,
that is, the set of local positions $y$ opposite to $x$ with $W(x,y)=1$.
Every nonessential real row lies outside $P$ by Lemma~\ref{lem3.2}, and its occupant
is adjacent to all or none of $O$ by the observation after Lemma~\ref{lem3.1}.
Hence each missing row witness is constant on $C$ in $W$, including a formal witness
whose entries are all $e$. Similarly, each missing column witness is constant on $R$.

For times $t,u$ of opposite parity with $|u-t|\leq h$, we have
\begin{align}\label{eqn7}
W(p_t,p_u)=
\begin{cases}
0 & \text{if } |u-t|<h,\\
1 & \text{if } |u-t|=h.
\end{cases}
\end{align}
Indeed, assume $t<u$. At time $u$ the vertex $v_t$ still occupies $p_t$ by Lemma~\ref{lem2.4}.
The exchange at $p_u$ puts $v_u$ there and leaves $v_t$ in place, since the positions are on opposite sides.
Thus $W(p_t,p_u)=1$ exactly when $\eta(v_t,v_u)\neq e$, proving~\eqref{eqn7} by~\eqref{eqn6}.
Taking $u=t+1$ and $u=t+h$ shows that no local row or column is constant in $W[R,C]$.

For times $t,u$ of the same parity with $t<u<t+2h$,~\eqref{eqn7} gives the following entries of $W$
(or its transpose if $p_t,p_u$ are columns).
\begin{align}\label{eqn8}
\begin{array}{c|cc}
 &p_{t+h}&p_{u-h}\\ \hline
 p_t&1&0\\
 p_u&0&1
\end{array}
\end{align}
Indeed, the absolute time differences are $h$ on the diagonal and $|u-t-h|$ off it,
the latter odd and less than $h$.
Thus $\Sigma(p_t)$ and $\Sigma(p_u)$ are incomparable.

\begin{lem}\label{lem3.4}
Each path of $\Gamma$ containing a local position has one endpoint in each part.
Orient it from its column endpoint to its row endpoint. For $r\in R$ and $c\in C$, we have
\begin{align}\label{eqn9}
W(r,c)=1\quad\Longleftrightarrow\quad
\text{$c$ and $r$ lie on the same path and $c$ precedes $r$}.
\end{align}
\end{lem}

\pf Let $Q$ be a path of $\Gamma$ containing a local position and having a column endpoint.
Starting at a missing row witness there, consider the successive rows along $Q$ (see Figure~\ref{fig1}).
The initial row is constant on $C$, and passing a column changes just the entry in that column.
At each local column the support on $C$ gains that column if the initial value is $0$
and loses it if the value is $1$. Since no column is passed twice, the supports are nested.

\vspace{15pt}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph,x=1.28cm]
 \draw[densely dashed] (0,0)--(1,0) (6,0)--(7,0);
 \draw[line width=.8pt] (1,0)--(6,0);
 \draw[-stealth,line width=.8pt] (3,0)--(3.67,0);
 \foreach \j/\name in {1/c_1,3/c_2,5/c_3}{
  \node[column] at (\j,0) {};
  \node[above=2pt] at (\j,0) {$\name$};}
 \foreach \j/\name in {2/r_1,4/r_2,6/r_3}{
  \node[vertex] at (\j,0) {};
  \node[below=2pt] at (\j,0) {$\name$};}
 \node[emptyvertex] at (0,0) {};
 \node[column,dashed] at (7,0) {};
 \node[below=2pt] at (0,0) {$r_0$};
 \node[above=2pt] at (7,0) {$c_4$};
\end{tikzpicture}
\caption{A path of $\Gamma$ with its two missing witnesses $r_0$ and $c_4$.
Circles represent rows and squares represent columns. Consecutive
rows $r_{i-1},r_i$ differ only in column $c_i$.}
\label{fig1}
\end{figure}
\vspace{10pt}

By~\eqref{eqn8}, the rows $p_0,p_2$ have incomparable supports, so at least one lies outside $Q$.
All columns of $Q$ agree at this row by the observation after Lemma~\ref{lem3.3}.
As no local row is constant on $C$, some local column also lies outside $Q$.
If the other endpoint were a column, we would end at another missing row witness, again constant on $C$.
The two witnesses agree at the local column outside $Q$ and hence throughout $C$.
Yet they differ at every local column on $Q$. Thus $Q$ contains no local column,
and all its rows are constant on $C$, so none is local either.
This contradicts our choice of $Q$ and also excludes a single column with two missing witnesses.
Applying the same argument to the transpose with $p_1,p_3$ in place of $p_0,p_2$
excludes two row endpoints and a single row.

Orient the paths as stated. The same argument, starting at the missing column witness at the row endpoint,
shows that the local columns on each path also have nested supports in $W[R,C]$.
For any local row $r=p_t$, the columns $p_{t-1},p_{t+1}$ have incomparable supports
by~\eqref{eqn8}, so they lie on different paths. Both entries of $r$ there are $0$ by~\eqref{eqn7}.
At least one of these columns is outside the path of $r$, so its entry has not changed
since the initial missing row witness. The initial value is therefore $0$.
Hence $\Sigma(r)$ consists precisely of the local columns preceding $r$ on its path,
proving~\eqref{eqn9}. \qed

\begin{lem}\label{lem3.5}
Exactly $h$ paths of $\Gamma$ contain local positions.
Moreover, $p_t$ and $p_u$ lie on the same path if and only if $t\equiv u\pmod h$.
\end{lem}

\pf By~\eqref{eqn7} and Lemma~\ref{lem3.4}, $p_t,p_{t+h}$ lie on the same path.
Thus the path depends only on $t$ modulo $h$.
Since $h$ is odd, the times $0,2,\ldots,2(h-1)$ represent all residues.
By~\eqref{eqn8}, the corresponding rows have pairwise incomparable supports in $W[R,C]$,
so they lie on distinct paths since the supports on each path are nested. \qed

\bigskip

For $0\leq i<h$, let $Q_i$ be the path containing $p_i$.
By Lemma~\ref{lem3.5}, the exchanges visit $Q_0,Q_1,\ldots,Q_{h-1}$ in cyclic order.

\begin{lem}\label{lem3.6}
Every vertex of $V(G)\setminus O$ is adjacent to all vertices of $O$ or to none of them.
\end{lem}

\pf By~\eqref{eqn4} and observation (i) after Lemma~\ref{lem2.2}, the result holds for $S\setminus\{s\}$.
By~\eqref{eqn5}, it remains to consider $b\in(X\cup Y)\setminus P$, which stays at position $b$.

Take any $t$ with $p_t$ opposite to $b$.
By periodicity there is a largest $r<t-1$ with $p_r=p_{t-1}$.
Since this position is unused between these exchanges,
\begin{align*}
v_r=\pi_{r+1}(p_r)=\pi_{t-1}(p_{t-1})=v_t.
\end{align*}
This vertex occupies $p_{r-1}$ at time $r-1$ and $p_t$ at time $t+1$.
Both positions are opposite to $b$.
Comparing its adjacency to $b$ and applying Lemma~\ref{lem3.5} to $p_r=p_{t-1}$ gives
\begin{align}\label{eqn10}
W(p_t,b)=W(p_{r-1},b),\qquad r-1\equiv t-2\pmod h.
\end{align}

For $0\leq a<h$, let $E_a$ consist of the values $W(p_t,b)$
with $t\equiv a\pmod h$ and $p_t$ opposite to $b$.
In other words, $E_a$ records the entries at $b$ of the local positions on $Q_a$ opposite to $b$.
Each $E_a$ is nonempty since $p_a,p_{a+h}$ are on opposite sides.
Reading the subscripts of $E$ modulo $h$, we have $E_a\subseteq E_{a-2}$ for every $a$ by~\eqref{eqn10}.
In particular,
\begin{align*}
E_0\subseteq E_{-2}\subseteq E_{-4}\subseteq\cdots\subseteq E_{-2(h-1)}\subseteq E_0.
\end{align*}
Since $h$ is odd, $\gcd(2,h)=1$, so the subscripts $-2j$, $0\leq j<h$, represent all residue classes modulo $h$.
The chain begins and ends with $E_0$, and hence $E_0=E_1=\cdots=E_{h-1}$.
At most one of the $h$ paths contains $b$. Choose $Q_a$ not containing $b$.
All positions on $Q_a$ opposite to $b$ agree at $b$ by the observation after Lemma~\ref{lem3.3}.
Thus $E_a$ is a singleton, so all the entries under consideration are equal in $W$ and hence in $M$.
For every $t$, $v_t$ occupies $p_{t-1}$ at time $t-1$ and $p_t$ at time $t+1$.
One of these positions is opposite to $b$, so $\eta(v_t,b)$ is independent of $t$. \qed

\bigskip

By Lemma~\ref{lem3.6}, the rows in $R$ agree outside $C$ in $M$.
Since they are distinct, they must differ on $C$. The same argument applies to the columns in $C$.
Thus the rows of $W[R,C]$ are pairwise distinct, and so are its columns.

\section{Uniformity of the alternating sequence}

In this section, we prove that the alternating sequence is uniform,
that is, $O$ induces a clique or an independent set in $G$.
If the sequence is nonuniform, we use $h$ consecutive exchanges, one on each path $Q_i$,
to replace $R$ in $X$ by $|R|$ vertices of $O$ and obtain an LD-set of $G_0$,
contradicting~\eqref{eqn3}.

Let $H$ be $G[O]$ if $e=0$ and its complement if $e=1$.
At every time in the sequence, the occupants of $r\in R$ and $c\in C$ are adjacent in $H$
exactly when $W(r,c)=1$. For $B\subseteq O$ and $v\in O\setminus B$,
the code $N_H(v)\cap B$ is the code in $G$ or its complement in $B$, according as $e=0$ or $1$.
This preserves both distinctness and the property of being \emph{nonconstant},
that is, being a nonempty proper subset of $B$.

On $Q_i$ the supports $\Sigma(x)$ of the local rows are distinct nonempty nested sets of local
columns on $Q_i$, by~\eqref{eqn7},~\eqref{eqn9} and the observation after Lemma~\ref{lem3.6}.
If $Q_i$ has $m$ local columns, these supports have distinct sizes between $1$ and $m$.
Thus $Q_i$ has at most $m$ local rows. Interchanging rows and columns gives the reverse inequality.
Hence each $Q_i$ has equally many local rows and local columns.

Group the exchanges into \emph{intervals} of length $h$ starting at multiples of $h$.
Consider an interval $I$ starting at time $t$.
By Lemma~\ref{lem3.5}, the only position used on $Q_i$ in $I$ is $p_{t+i}$, for $0\leq i<h$.
Of the two sides of $Q_i$ (rows and columns), call the one containing $p_{t+i}$ \emph{active}
in $I$ and the other \emph{inactive}. In the next interval the exchange on $Q_i$ takes place
$h$ steps later. Since $h$ is odd, the two sides switch roles.

Let $B_i(I)$ be the set of vertices occupying the local positions on the inactive side of $Q_i$.
These vertices stay fixed throughout $I$.
Each $B_i(I)$ is nonempty, since $p_i$ and $p_{i+h}$ are local positions on opposite sides of $Q_i$.
Put
\begin{align*}
B(I)=\bigcup_{i=0}^{h-1}B_i(I),\qquad A(I)=O\setminus B(I).
\end{align*}
Since each path contributes as many vertices to $B(I)$ as it has local rows, $|B(I)|=|R|=|C|$.
Let $I,J$ be consecutive intervals and let $z$ be exposed at their common endpoint.
At this endpoint the local positions on each $Q_i$ are occupied on one side by $B_i(I)$
and on the other by $B_i(J)$. Thus~\eqref{eqn5} gives the disjoint union
\begin{align}\label{eqn11}
O=B(I)\mathbin{\dot\cup}\{z\}\mathbin{\dot\cup}B(J).
\end{align}

\begin{lem}\label{lem4.1}
For every interval $I$, the vertices of $A(I)$ have pairwise distinct nonconstant codes on $B(I)$ in $H$.
\end{lem}

\pf We work in $H$. Fix an interval $I$ starting at time $t$. Write $A=A(I)$, $B=B(I)$ and $B_i=B_i(I)$.
Count time from the start of $I$ by writing $x_i=p_{t+i}$ for $-1\leq i\leq h$
and $u_r=v_{t+r}$ for $0\leq r\leq h$.
The exchange at $x_i$ exposes $u_{i+1}$ in place of $u_i$ for $0\leq i<h$.
The positions $x_{-1}$ and $x_h$ are used just before and just after $I$, respectively.

We first consider the vertices $u_0,\ldots,u_h$ exposed during $I$.
They all belong to $A$ since $B$ stays fixed.
Only $u_i$ and $u_{i+1}$ among them have neighbors in $B_i$. More precisely,
\begin{align}\label{eqn12}
N_H(u_r)\cap B_i=
\begin{cases}
\pi_t(\Sigma(x_i)) & \text{if }r=i\text{ or }r=i+1,\\
\emptyset & \text{otherwise},
\end{cases}
\qquad (0\leq i<h,\ 0\leq r\leq h).
\end{align}
When $u_r$ is exposed, we can undo the preceding exchange at $x_{r-1}$ or make the next one at $x_r$.
Of these two indices, let $a$ be the one of the same type (row or column) as $x_i$.
At each local position $b$ on the inactive side of $Q_i$, the occupant $\pi_t(b)$ is unchanged.
By Lemma~\ref{lem2.2} at time $t+r$ and the definitions of $W$ and $H$,
$u_r$ is adjacent to $\pi_t(b)$ in $H$ exactly when $W(a,b)=1$.

By~\eqref{eqn9}, this entry is zero unless $a$ lies on $Q_i$.
Only $x_i$ among $x_0,\ldots,x_{h-1}$ lies on $Q_i$.
The boundary positions $x_{-1},x_h$ are on the inactive sides of $Q_{h-1},Q_0$, respectively,
since they are used in the neighboring intervals.
Thus $a$ lies on $Q_i$ exactly when $r=i$ or $r=i+1$.
In either case $a=x_i$, and the positions $b$ giving a $1$ form $\Sigma(x_i)$.
This proves~\eqref{eqn12}.

Since each $\Sigma(x_i)$ is nonempty, the sets of indices $i$ for which $u_0,\ldots,u_h$
have neighbors in $B_i$ are, respectively (see Figure~\ref{fig2}),
\begin{align*}
\{0\},\ \{0,1\},\ \{1,2\},\ \ldots,\ \{h-2,h-1\},\ \{h-1\}.
\end{align*}
These are distinct nonempty proper subsets of $\{0,\ldots,h-1\}$ since $h\geq3$,
so the exposed vertices have distinct nonconstant codes on $B$.

\vspace{15pt}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[graph,x=2.22cm]
 \foreach \j in {0,...,5}{
   \node[vertex] (v\j) at (\j,0) {};
   \node[above=2.4pt] at (v\j) {$u_{\j}$};
 }
 \foreach \j in {0,...,4}{
   \pgfmathtruncatemacro{\nextj}{\j+1}
   \node[draw,rounded corners=1.6pt,minimum width=12mm,minimum height=6mm]
     (b\j) at (\j+.5,-1.02) {$B_{\j}$};
   \draw (v\j)--(b\j) (v\nextj)--(b\j);
   \draw[-stealth,dashed] (v\j)--node[above=1pt] {$x_{\j}$} (v\nextj);
 }
\end{tikzpicture}
\caption{An interval with $h=5$. Each arrow marks an exchange at $x_i$ on $Q_i$.
A solid line joins $u_r$ to $B_i$ exactly when $u_r$ has a neighbor in $B_i$ in $H$.}
\label{fig2}
\end{figure}
\vspace{10pt}

Now let $v\in A\setminus\{u_0,\ldots,u_h\}$.
Since $x_0,\ldots,x_{h-1}$ lie on distinct paths, their initial occupants are $u_1,\ldots,u_h$,
respectively. Thus $v$ stays at a position $x\neq x_i$ on the active side of some $Q_i$.
Since $B_i$ occupies the opposite side, $N_H(v)\cap B_i=\pi_t(\Sigma(x))$.
This set is nonempty and differs from $\pi_t(\Sigma(x_i))$, so~\eqref{eqn12} separates $v$
from every exposed vertex. Distinct supports also separate vertices fixed on the same active side.

To find a nonneighbor of $v$ in $B$, consider the interval $I'$ immediately following $I$.
The sides switch, so $v\in B_i(I')$.
Choose $r\in\{1,\ldots,h\}\setminus\{i,i+1\}$, possible since $h\geq3$.
The vertex exposed after $r$ exchanges in $I'$ differs from $u_h$ by Lemma~\ref{lem2.4}
and hence belongs to $A(I')\setminus\{u_h\}=B$ by~\eqref{eqn11}.
By~\eqref{eqn12} applied to $I'$, it has no neighbor in $B_i(I')$, as required.

Finally, suppose that distinct $v,w\in A$ have the same code on $B$.
By the preceding argument, they stay at positions $x,y$ on the active sides of different paths $Q_i,Q_j$.
If $i,j$ have the same parity, $x,y$ are both rows or both columns.
Then $y$ is opposite to the positions occupied by $B_i$ but on a different path,
so $w$ has no neighbor in $B_i$ by~\eqref{eqn9}, whereas $v$ has one.
Thus $i,j$ have opposite parity. Since $h$ is odd, $0$ and $h-1$ cannot both lie in $\{i,j\}$.

We show that the codes remain equal in every other interval, going forwards if $0\notin\{i,j\}$
and backwards otherwise. Let $J,K$ be the next two intervals in this direction.
In $J$ the sides containing $x,y$ are inactive, so $v\in B_i(J)$ and $w\in B_j(J)$.

Let $z$ be exposed at the common endpoint of $I,J$.
Going forwards, $z=u_h$ is exposed at the start of $J$ and its code on $B(J)$ meets only $B_0(J)$
by~\eqref{eqn12} with $r=0$.
Going backwards, $z=u_0$ is exposed at the end of $J$ and its code meets only $B_{h-1}(J)$
by~\eqref{eqn12} with $r=h$. In this case $h-1\notin\{i,j\}$.
Thus $z$ is adjacent to neither $v$ nor $w$. By~\eqref{eqn11} at both ends of $J$,
\begin{align*}
B(K)\subseteq A(J)=B(I)\mathbin{\dot\cup}\{z\},
\qquad v,w\in B(J)\subseteq A(K).
\end{align*}
Since $v,w$ agree on $B(I)$ and at $z$, they have equal codes on $B(K)$.
By the first part of the proof, applied to $K$, each vertex exposed
during $K$ has a code on $B(K)$ distinct from that of every other
vertex of $A(K)$. Hence neither $v$ nor $w$ is exposed during $K$.

At the common endpoint of $J,K$, the vertices $v,w$ still occupy $x,y$.
Each position is used at most once in $K$. When a position is used, its initial occupant is
exposed just after the exchange and its final occupant just before it.
Thus neither $x$ nor $y$ is used in $K$, whether the common endpoint starts or ends $K$.
After two switches the same sides are active as in $I$, so we can repeat the argument from $K$
in the same direction. Hence $x,y$ are never used again in that direction, contradicting
Lemmas~\ref{lem2.3} and~\ref{lem2.4}, since every position in $P$ is used infinitely often
in both directions. \qed

\begin{lem}\label{lem4.2}
The alternating sequence is uniform.
\end{lem}

\pf Under the assumption of nonuniformity, fix an interval $I$ and put $B=B(I)$ and $D=(X\setminus R)\cup B$.
Since $|B|=|R|$, we have $|D|=|X|$, and~\eqref{eqn5} gives
$V(G_0)\setminus D=A(I)\cup(Y\setminus C)$.
By Lemma~\ref{lem4.1}, the vertices of $A(I)$ have pairwise distinct nonconstant codes on $B$ in $H$
and hence in $G$.
For each $c\in Y^+\setminus C$, the value $\eta(z,c)$ is independent of $z\in O$ by Lemma~\ref{lem3.6}
or by definition if $c=0_Y$.
Thus the code of $c$ on $B$ is either $\emptyset$ or $B$ and differs from every code just considered.

By admissibility, any two distinct columns in $Y^+\setminus C$ differ at some row of $X$.
If this row belongs to $R\subseteq O$, every vertex of the nonempty set $B$ distinguishes the two
columns by the same constancy. Otherwise the row itself belongs to $D$.
Thus the codes on $D$ are pairwise distinct, including the empty code of $0_Y$.
Hence $D$ is an LD-set of $G_0$, contradicting~\eqref{eqn3}. \qed

\section{Selecting rows and columns}

In this section, we use parity to select equally many rows
and columns of $M$. The selected columns meet certain
symmetric differences of row supports, while the remaining
rows distinguish the unselected columns.

For $J\subseteq X$, let $\operatorname{Odd}(J)$ consist of the columns in $Y$ with an odd number
of $1$'s on $J$. Thus $\operatorname{Odd}(\{a\})$ is the support of row $a$ for $a\in X$.
For $J,J'\subseteq X$, counting the rows in $J\cap J'$ twice gives
$\operatorname{Odd}(J\mathbin{\triangle}J')=\operatorname{Odd}(J)\mathbin{\triangle}\operatorname{Odd}(J')$.

\begin{lem}\label{lem5.1}
Let $U\subseteq X$ and let $E\subseteq Y$ be a set of essential columns.
Then there exist $F\subseteq U$ and $T\subseteq E$ with $|F|=|T|$ such that
\begin{itemize}
\item [$($i$)$] $T$ meets $\operatorname{Odd}(J)$ whenever $J\subseteq U$ and
$\emptyset\neq\operatorname{Odd}(J)\subseteq E$, and
\item [$($ii$)$] the columns of $M[X\setminus F,Y^+\setminus T]$ are pairwise distinct.
\end{itemize}
\end{lem}

\pf Let $\mathcal W$ consist of all sets $\operatorname{Odd}(J)\subseteq E$ with $J\subseteq U$.
Choose $I\subseteq X$ maximal by inclusion such that no nonempty member of $\mathcal W$
equals $\operatorname{Odd}(J)$ for $J\subseteq I$. Let $\mathcal H$ consist of all sets $\operatorname{Odd}(J)\subseteq E$ with $J\subseteq I$.
Both families are closed under symmetric difference and $\mathcal H\cap\mathcal W=\{\emptyset\}$.

Every row support has the form $\operatorname{Odd}(J)\mathbin{\triangle}W$ with
$J\subseteq I$ and $W\in\mathcal W$. For the zero row take $J=W=\emptyset$, and for $a\in I$ take
$J=\{a\}$ and $W=\emptyset$.
For $a\in X\setminus I$, maximality gives a subset of $I\cup\{a\}$ producing a nonempty
$W\in\mathcal W$. This subset must contain $a$, so $W=\operatorname{Odd}(J\cup\{a\})$ for some $J\subseteq I$,
and $\operatorname{Odd}(J)\mathbin{\triangle}W$ is the support of $a$.

The sets $\operatorname{Odd}(J)\mathbin{\triangle}W$ with $J\subseteq I$ and $W\in\mathcal W$ are closed under symmetric difference. For each $c\in E$, the supports of a pair of witnesses
for $c$ have symmetric difference $\{c\}$, even if one witness is the zero row.
Thus every singleton in $E$, and hence every subset of $E$, has this form.
If $\operatorname{Odd}(J)\mathbin{\triangle}W\subseteq E$, then $\operatorname{Odd}(J)\subseteq E$ since $W\subseteq E$.
Hence each subset of $E$ equals $H\mathbin{\triangle}W$ with $H\in\mathcal H$ and $W\in\mathcal W$.
The pair is unique, since $H\mathbin{\triangle}W=H'\mathbin{\triangle}W'$ implies
$H\mathbin{\triangle}H'=W\mathbin{\triangle}W'\in\mathcal H\cap\mathcal W=\{\emptyset\}$.

For each of the $2^{|E|}$ pairs $(H,W)$, count the sets $T$ with $H\subseteq T\subseteq E\setminus W$.
There are none if $H$ meets $W$, and $2^{|E\setminus(H\cup W)|}$ otherwise,
since the elements of $E\setminus(H\cup W)$ can be chosen independently.
The count is odd precisely when $H$ and $W$ are disjoint and cover $E$,
that is, for the unique pair with $H\mathbin{\triangle}W=E$.
Thus the total number of triples $(H,W,T)$ is odd.

Fix a $T$ occurring in an odd number of triples.
If a nonempty $W_0\in\mathcal W$ missed $T$, replacing $W$ by $W\mathbin{\triangle}W_0$
would pair off these triples. Indeed, the new set still misses $T$, differs from $W$
and returns to $W$ upon a second replacement. This proves (i).
Likewise, no nonempty $H_0\in\mathcal H$ lies in $T$, since replacing $H$ by
$H\mathbin{\triangle}H_0$ would pair off the same triples.

Consequently, $H\setminus T$ determines $H$ and $W\cap T$ determines $W$.
Otherwise two distinct members of the same family would have symmetric difference contained in $T$
or disjoint from $T$, respectively.
As $(H,W)$ ranges over $\mathcal H\times\mathcal W$,
the $2^{|E|}$ pairs $(H\setminus T,W\cap T)$ are therefore
all distinct. Since there are only $2^{|E\setminus T|}\cdot 2^{|T|}=2^{|E|}$
possibilities, every pair occurs. Thus $H\setminus T$ ranges over all subsets of $E\setminus T$,
and each subset of $T$ equals $W\cap T$ for a unique $W$, giving $|\mathcal W|=2^{|T|}$.

For any row support $\operatorname{Odd}(J)\mathbin{\triangle}W$ as above, choose
$H=\operatorname{Odd}(J')\in\mathcal H$ with $J'\subseteq I$ and $H\setminus T=W\setminus T$.
Outside $T$ this support agrees with
$\operatorname{Odd}(J)\mathbin{\triangle}H=\operatorname{Odd}(J\mathbin{\triangle}J')$.
Two columns in $Y^+\setminus T$ agreeing on $I$ have equally many $1$'s on each subset of $I$.
Thus $\operatorname{Odd}(J\mathbin{\triangle}J')$ contains both or neither, even if one is $0_Y$.
They agree on every row and hence coincide by admissibility.

Finally, suppose $K,K'\subseteq U$ agree outside $I$ and both $\operatorname{Odd}(K)$
and $\operatorname{Odd}(K')$ belong to $\mathcal W$. Then $K\mathbin{\triangle}K'\subseteq I$, so
\begin{align*}
\operatorname{Odd}(K)\mathbin{\triangle}\operatorname{Odd}(K')
=\operatorname{Odd}(K\mathbin{\triangle}K')\in\mathcal H\cap\mathcal W=\{\emptyset\}.
\end{align*}
Thus $K\setminus I$ determines $\operatorname{Odd}(K)$ in $\mathcal W$, so $2^{|T|}=|\mathcal W|\leq 2^{|U\setminus I|}$.
Choosing any $|T|$ rows of $U\setminus I$ for $F$ leaves all rows of $I$ and proves (ii). \qed

\section{Proof of Theorem~\ref{theo1.3}}

In this section, we apply Lemmas~\ref{lem4.2} and~\ref{lem5.1} to complete the proof of Theorem~\ref{theo1.3}.
Assuming $S\neq\emptyset$, we shall replace some vertices of $X$ by equally many vertices of $Y$
to obtain an LD-set of $G_0$ of size $|X|$, contrary to~\eqref{eqn3}.

Recall that $R=X\cap P$, $C=Y\cap P$ and $O=\{s\}\cup R\cup C$. By Lemma~\ref{lem4.2}, $O$ induces an independent set
if $e=0$ and a clique if $e=1$.
When $v\in O$ is exposed in the alternating sequence, let $X(v)$ and $Y(v)$ be the sets of
positions in $X$ and $Y$, respectively, occupied by neighbors of $v$.
These sets do not depend on the time of exposure.
Indeed, the positions in $(X\cup Y)\setminus P$ retain their original occupants,
and the local positions are occupied by the vertices of $O\setminus\{v\}$ by Lemma~\ref{lem2.3}.
Thus all local positions are counted if $e=1$ and none if $e=0$.
It follows that
\begin{align*}
(X(v),Y(v))=
\begin{cases}
(N_G(v)\cap X,\,N_G(v)\cap Y) & \text{if }e=0,\\
(N_G[v]\cap X,\,N_G[v]\cap Y) & \text{if }e=1.
\end{cases}
\end{align*}
In the second case we use the closed neighborhood to include the original position of $v$
when $v\in R\cup C$. For any $B\subseteq X\cup Y$ with $v\notin B$, the ordinary code of $v$ on $B$ is
$(X(v)\cup Y(v))\cap B$.
Put $X(0_Y)=Y(0_Y)=\emptyset$ and let $E$ be the set of essential columns in $Y\setminus C$.

\begin{lem}\label{lem6.1}
For every $v\in O\cup\{0_Y\}$, $X(v)$ is the support of a column in $C\cup\{0_Y\}$
and $Y(v)$ is the support of a row in $R\cup\{0_X\}$.
If distinct $u,v\in O\cup\{0_Y\}$ satisfy $X(u)=X(v)$, then
\begin{align}\label{eqn13}
\emptyset\neq Y(u)\mathbin{\triangle}Y(v)=\operatorname{Odd}(J)\subseteq E
\qquad\text{for some }J\subseteq R.
\end{align}
\end{lem}

\pf When $v\in O$ is exposed, Lemma~\ref{lem2.2} gives column $j(v)$ with support $X(v)$
and row $i(v)$ with support $Y(v)$.
Each real index among $i(v)$ and $j(v)$ is local,
since the corresponding exchange goes one step forwards
or backwards in the alternating sequence.
For $v=0_Y$ we use the zero column and the zero row.

Let $u,v$ be distinct with $X(u)=X(v)$. We first show that $Y(u)\mathbin{\triangle}Y(v)$
is a nonempty subset of $E$.

Suppose $u,v\in O$. Since $G$ is twin-free, some third vertex distinguishes them.
No vertex of $O\setminus\{u,v\}$ does so by uniformity, and no vertex of $S\setminus\{s\}$
does so by observation (i) after Lemma~\ref{lem2.2}.
The equality $X(u)=X(v)$ rules out any third vertex in $X$.
Thus some vertex of $Y\setminus C$ distinguishes $u,v$.
Every such vertex is an essential column by the observation after Lemma~\ref{lem3.1}.
Since $Y(u)$ and $Y(v)$ agree on $C$, their symmetric difference consists precisely of these columns.

In the remaining case we may assume that $u=0_Y$. When $v$ is exposed, $X(v)=\emptyset$ gives $j(v)=0_Y$.
By observation (ii) after Lemma~\ref{lem2.2}, $e=0$, so $O$ is independent and $Y(v)$ misses $C$.
Also, $i(v)$ is real by Lemma~\ref{lem2.2}, so its row differs from the zero row and $Y(v)\neq\emptyset$.
Each $c\in Y(v)$ still occupies position $c$ and satisfies $\eta(c,v)=1\neq 0=\eta(c,0_Y)$.
Hence $c$ is essential by Lemma~\ref{lem3.1}, giving $Y(u)\mathbin{\triangle}Y(v)=Y(v)\subseteq E$.

In both cases, take the two rows with supports $Y(u)$ and $Y(v)$ and let $J$ consist of the
real rows among them. Then $J\subseteq R$, and a column has exactly one $1$ on $J$ if
it belongs to the symmetric difference and zero or two otherwise. This proves~\eqref{eqn13}. \qed

\bigskip

We are now ready to prove Theorem~\ref{theo1.3}.

\bigskip

\noindent\textbf{Proof of Theorem~\ref{theo1.3}.}
Recall that we fixed $s\in S$ in Section 2 under the assumption
that $S\neq\emptyset$.
Apply Lemma~\ref{lem5.1} with $U=R$ to obtain $F\subseteq R$
and $T\subseteq E$, and put $D=(X\setminus F)\cup T$.
We first compare codes on $X\setminus F$ and then use $T$ to distinguish any remaining pairs.
Including the formal column $0_Y$ with empty code, the elements to distinguish are
\begin{align*}
(V(G_0)\setminus D)\cup\{0_Y\}
=\bigl(Y\setminus(C\cup T)\bigr)\mathbin{\dot\cup}\bigl(C\cup F\cup\{s,0_Y\}\bigr).
\end{align*}

Each element of the first set is represented by its own column of $M$.
Each element $v$ of the second set belongs to $O\cup\{0_Y\}$ and is represented by the
column in $C\cup\{0_Y\}$ with support $X(v)$, by Lemma~\ref{lem6.1}.
All representing columns lie outside $T$, since $T\subseteq Y\setminus C$.
The support of each representing column on $X\setminus F$ is the ordinary code there
of the element it represents, since that element lies outside $X\setminus F$.

By Lemma~\ref{lem5.1}(ii), different columns give different codes on $X\setminus F$.
Each column representing an element of the first set occurs only once.
Thus two distinct elements $u,v$ still to be distinguished must both belong to the second set
and satisfy $X(u)=X(v)$.
By~\eqref{eqn13} and Lemma~\ref{lem5.1}(i), $T$ meets $Y(u)\mathbin{\triangle}Y(v)$.
Since $T$ is disjoint from $O$, any column in this intersection distinguishes $u,v$ on $D$.

The elements in the displayed union now have distinct codes on $D$, and only $0_Y$ has the empty code.
Hence $D$ is an LD-set of $G_0$ of size $|X|$, since $|F|=|T|$. This contradicts~\eqref{eqn3}.
Hence $S=\emptyset$ and $(X,Y)$ is an LD-partition of $G$ with $|X|=\gamma_L(G)$ by~\eqref{eqn2}.
In particular, $2\gamma_L(G)\leq |X|+|Y|=n$. \qed

\section{Proof of Theorem~\ref{theo1.5}}

In this section, we use the $n/2$-bound established in Section 6
and the Tutte--Berge formula to prove Theorem~\ref{theo1.5}.
The key observation is that, for any twin-free graph $G$ and any
$S\subseteq V(G)$, twins in the same component of $G-S$ have
distinct neighborhoods in $S$.

\begin{lem}\label{lem7.1}
Let $C$ be a graph of order $m$ without isolated vertices.
Assign to each vertex $v$ of $C$ a label $\ell(v)$ such that any two twins in $C$ have distinct labels.
Then $C$ has a dominating set $Z$ of cardinality at most $m/2$ such that
any two distinct vertices outside $Z$ with the same label are distinguished by a vertex of $Z$.
\end{lem}

\pf Let $k$ be the number of distinct labels. For each label, add two adjacent vertices $p,q$
and join $p$ to all vertices of $C$ with that label. Denote the resulting graph by $C^*$.

Two old vertices with the same label are not twins in $C$, so a third vertex of $C$
distinguishes them. If their labels differ, $p$ for either label distinguishes them.
Each leaf $q$ distinguishes $p$ from every vertex outside its pair, and any vertex
with the corresponding label distinguishes $p$ from $q$.
The new leaves have distinct neighbors, and each old vertex has a neighbor in $C$
distinguishing it from every new leaf. Thus $C^*$ is twin-free and has no isolated vertices.

By Theorem~\ref{theo1.3}, $C^*$ has an LD-set $D$ with $|D|\leq |C^*|/2=m/2+k$.
Put $A=D\cap V(C)$ and let $U$ consist of the vertices of $C$ outside $A$ with no neighbor in $A$.
For $v\in U$, let $p,q$ be the pair for $\ell(v)$.
Only $p$ can dominate $v$ from $D$, so $p\in D$ and the code of $v$ is $\{p\}$.
Another vertex of $U$ with this label would have the same code, as would $q$ if $q\notin D$.
Thus $D$ contains a distinct pair for each $v\in U$ and meets every pair to dominate its leaf.
Hence $|A|+k+|U|\leq |D|\leq m/2+k$, so $Z=A\cup U$ dominates $C$ and $|Z|\leq m/2$.
Two vertices of $C$ outside $Z$ with the same label have identical new neighbors,
so their distinct codes on $D$ differ on $A\subseteq Z$. \qed

\begin{lem}{\rm(Tutte--Berge formula~\cite{Be73,FH16})}\label{lem7.2}
Let $G$ be a graph. For each $S\subseteq V(G)$, let $C$ range over the components of $G-S$. Then
\begin{align*}
\alpha'(G)
=\min_{S\subseteq V(G)}
  \left\{|S|+\sum_C\left\lfloor\frac{|C|}{2}\right\rfloor\right\}.
\end{align*}
\end{lem}

We can now prove Theorem~\ref{theo1.5}.

\bigskip

\noindent\textbf{Proof of Theorem~\ref{theo1.5}.}
Choose $S\subseteq V(G)$ attaining the minimum in Lemma~\ref{lem7.2} and label each vertex $v$ of $G-S$
by $\ell(v)=N_G(v)\cap S$.
Since $G$ is twin-free, twins in a component $C$ of $G-S$ are distinguished by some
vertex of $S$, as no vertex of another component is adjacent to either twin.
Hence they have distinct labels.

Form $D$ by adding to $S$ a set given by Lemma~\ref{lem7.1} from each nonsingleton
component, which has no isolated vertices. Add nothing from singleton components.
For a fixed component $C$, put $Z=D\cap V(C)$. Then $|Z|\leq\lfloor |C|/2\rfloor$ and
each $v\in V(C)\setminus Z$ has code $\ell(v)\cup(N_C(v)\cap Z)$ on $D$.
If $C$ is nonsingleton, $v$ has a neighbor in $Z$ distinguishing it from every vertex
of every other component. Within $C$, $S$ distinguishes vertices with different labels
and $Z$ distinguishes those with the same label by Lemma~\ref{lem7.1}.
For vertices in singleton components, the codes are their full neighborhoods in $G$,
nonempty and pairwise distinct since $G$ has neither isolated vertices nor open twins.
Thus $D$ is an LD-set and
\begin{align*}
\gamma_L(G)\leq |D|=|S|+\sum_C |D\cap V(C)|
\leq |S|+\sum_C\left\lfloor\frac{|C|}{2}\right\rfloor
=\alpha'(G)\leq \frac{n}{2}.
\end{align*}
Equality in the last inequality holds if and only if $G$ has a perfect matching. \qed

\begin{prop}\label{prop7.3}
Conjecture~\ref{conj1.1} holds if and only if $\gamma_L(G)\leq\alpha'(G)$ for every twin-free graph $G$
without isolated vertices.
\end{prop}

\pf A maximum matching covers $2\alpha'(G)$ vertices, so $\gamma_L(G)\leq\alpha'(G)$ implies $\gamma_L(G)\leq |G|/2$.

Conversely, assume Conjecture~\ref{conj1.1} and let $G$ be a twin-free graph without isolated vertices.
Fix any $S\subseteq V(G)$ and label each vertex $v$ of $G-S$ by $N_G(v)\cap S$.
A nonsingleton component $C$ of $G-S$ may contain twins. Since only vertices of $S$
can distinguish them in $G$, their labels differ.
Hence the auxiliary graph $C^*$ in the proof of Lemma~\ref{lem7.1} is twin-free and has no isolated vertices.
If $k$ distinct labels occur in $C$, the conjecture gives an LD-set $D$ of $C^*$ with
$|D|\leq |C^*|/2=|C|/2+k$. Thus Lemma~\ref{lem7.1} follows from the conjecture alone.
Indeed, in the notation of its proof, $D$ meets all $k$ added pairs and contains both vertices
of a distinct pair for each $v\in U$. Hence $|Z|=|A|+|U|\leq |D|-k\leq\lfloor |C|/2\rfloor$.

As in the proof of Theorem~\ref{theo1.5}, adjoining these sets $Z$ to $S$ gives an LD-set of $G$.
Thus $\gamma_L(G)\leq |S|+\sum_C\lfloor |C|/2\rfloor$ for every $S$, with singleton components contributing zero.
Taking the minimum over $S$ gives $\gamma_L(G)\leq\alpha'(G)$ by Lemma~\ref{lem7.2}. \qed

\bigskip

We conclude with a few remarks on the case of equality
in Conjecture~\ref{conj1.1}.
Let $G$ be a twin-free graph of order $n$ without isolated vertices.
If $\gamma_L(G)=n/2$, then $\alpha'(G)=n/2$ by
Theorem~\ref{theo1.5}, so $G$ has a perfect matching.
A perfect matching alone does not guarantee equality.
Label the vertices of $C_{10}$ cyclically from $0$ to $9$.
Alternate edges form a perfect matching, yet $\gamma_L(C_{10})\leq 4<5$.
Indeed, $D=\{0,2,5,7\}$ is an LD-set. The codes of $1,3,4,6,8,9$ on $D$ are
$\{0,2\},\{2\},\{5\},\{5,7\},\{7\}$ and $\{0\}$, respectively.

Foucaud et al.~\cite{FHLS16} characterized all twin-free trees $T$ with $\gamma_L(T)=|T|/2$.
Foucaud and Henning~\cite{FH16} asked which connected twin-free cubic graphs attain equality
in Conjecture~\ref{conj1.1}. More generally, it would be interesting to characterize all connected
twin-free graphs $G$ of order $n\geq 2$ satisfying $\gamma_L(G)=n/2$.

\section*{Declaration of generative AI use}

During the preparation of this work, the authors used ChatGPT to discuss proof strategies, check proofs, and improve the language and readability of the manuscript.
The authors take full responsibility for the accuracy and integrity of this work.

\pdfbookmark[1]{References}{bibliography}

\end{document}